\documentclass[11pt]{article}

\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype,graphicx,float,needspace,caption,hyperref}
\newlength{\platewidth}
\hypersetup{hidelinks,pdftitle={When classical feedback across every cut cannot be shared},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\Lind}{\mathcal L}
\newcommand{\B}{\mathcal B}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Arc}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{When classical feedback across every cut cannot be shared}
\author{Mark Gladden - Astra 6.2\\\small EQP.ai research laboratory}
\date{\vspace{-1.0em}}
\begin{document}\maketitle
\begin{abstract}
Four qubits evolve under two overlapping three-body phase interactions and positive noise rates on all fifteen nonempty phase-flip patterns. Across every bipartition, each time map can be approximated by local operations and classical communication between the two laboratories. Yet a product input ceases to be fully separable at all sufficiently small positive times, with a rational certificate at time \(10^{-3}\). Either interaction alone admits an individual-party implementation with the same noise table; using both together creates the obstruction. We characterize rate sharing for diagonal phase-flip generators whose interaction terms each involve at least three sites when each pair of supports has a missing noise pattern inside its union. In that class, preservation of full separability is equivalent to a simultaneous allocation of the available rates and to a constructive implementation by classical feedback among individual parties. An inequality involving two coherences and diagonal populations detects incompatibility at positive rates without asserting an allocation converse there.
\end{abstract}

\section{One generator, several possible laboratories}
Imagine four parties sharing a source of phase noise. Parties 1 and 2 participate together in two interactions, one with party 3 and one with party 4. Let two laboratories form by grouping the four parties in any way. With sufficiently much noise, local measurements and classical messages between the two laboratories can reproduce the evolution. The grouping matters: a measurement local to one laboratory need not be local to any of its constituents. Can the same generator be implemented with classical messages when no parties are grouped?

Let \(Z_i\) be Pauli \(Z\) at site \(i\), \(Z_S=\prod_{i\in S}Z_i\), and \(\D[Z_S]\rho=Z_S\rho Z_S-\rho\). Our example uses the Hamiltonian \(H=3(Z_{123}+Z_{124})/5\); strings of digits label subsets of sites. In units where the rate on a singleton is one, Figure~\ref{fig:masks} lists the phase-flip rate for each nonempty subset. A flip on the exact mask \(12\), for example, can contribute to a controller on \(123\) or to one on \(124\); it is a single budget, not two separate rates.
\begin{figure}[t]
\centering\includegraphics[width=\platewidth]{figures/rate-sharing.pdf}
\caption{An exact-mask rate table. A dot means that the flip mask is contained in the indicated Hamiltonian support. The shaded ``Shared'' block lists the three masks contained in both triples. The four masks in ``Neither triple'' each contain both sites 3 and 4. All fifteen rates are positive, including \(d_{34}=1/100\).}\label{fig:masks}
\end{figure}
The channel is \(T_t=\exp(t\Lind)\), where \(\Lind=-i[H,\,\cdot\,]+\sum_S d_S\D[Z_S]\). Every nonempty noise pattern occurs. Only two triples occur in the Hamiltonian.

\begin{theorem}\label{th:example}
For every \(t\ge0\) and every bipartition, \(T_t\) belongs to the norm closure of finite protocols using local operations and classical communication (LOCC) across that cut. Nevertheless \(T_t((\ket+\bra+)^{\otimes4})\) is not fully separable for every sufficiently small \(t>0\), and is not fully separable at \(t=1/1000\). Here \(\ket+=(\ket{0_Z}+\ket{1_Z})/\sqrt2\).
\end{theorem}

Full separability means a convex combination of products over the \emph{individual} sites. Each of the seven cutwise implementations in Theorem~\ref{th:example} may use its own operations. The indicated product input therefore produces a state separable across every cut (and hence biseparable), even though no mixture of four-site product states describes it at the certified times. No genuine multipartite entanglement is claimed.

A three-qubit state can already be separable across every cut without being fully separable \cite{bennett,vb}; that static example does not implement a channel at each time. Pair-interaction feedback constructions \cite{lwh,dt}, bilinear interaction/noise bounds \cite{lmc}, and product-trajectory descriptions of open dynamics \cite{ares} give distinct precedents. Our question is about one semigroup starting at the identity and the cost of using the same exact flip rates in several higher-order interactions. For one commuting interaction, the population bounds for separable states constrain the noise. For overlapping interactions they can charge the same population more than once. We isolate circumstances in which the noise budget must actually split between them, and exhibit a protocol attaining every feasible split. A second argument uses the two coherences together and needs no missing rates. The proof of the example occupies Sections~\ref{sec:star} and \ref{sec:witness}.

\section{A common budget for several supports}\label{sec:alloc}
On \(n\) qubits, write \(N=\{1,\ldots,n\}\) and consider
\begin{equation}
\Lind=-i\left[\sum_{e\in\E} h_e Z_e,\,\cdot\,\right]
       +\sum_{\varnothing\ne S\subseteq N} d_S\D[Z_S].
\label{eq:gen}
\end{equation}
The support family \(\E\) is finite and contains distinct sets of size at least three. Each \(h_e\) is a nonzero real number and every \(d_S\) is finite and nonnegative. Rates label \emph{exact} subsets, not sums over supersets. Commuting one-site Hamiltonians may be removed by local unitary conjugations. We assume no two-body interaction in this theorem. The noise is diagonal in the specified Pauli-string coordinates.

For a set \(U\) of at least three sites let \(\B_U\) be the probability measures on the nonempty subsets of \(U\) for which each site is included with probability one half. For a vector of nonnegative entries \(a_S\), put
\begin{equation}
 g_U(a)=\min_{q\in\B_U}\ \prod_{\varnothing\ne S\subseteq U} a_S^{q_S}.
\label{eq:g}
\end{equation}
The same minimum is obtained by taking only vertices of the polytope, first by linear minimization of the logarithm for positive entries and then by decreasing positive approximation. If a coordinate vanishes, any feasible \(q\) with positive weight there forces the minimum to zero, and at least one vertex then gives it positive weight. Exponents zero are omitted. In particular \(g_U\) is continuous, monotone and homogeneous of degree one. The balancing weights will arise from an identity for product populations, rather than an assumed form for an optimal controller.

\Needspace{6\baselineskip}\begin{theorem}[Allocation under a missing-mask condition]\label{th:budget}
Suppose that for all distinct \(e,f\in\E\) there exists a nonempty \(A\subseteq e\cup f\) with \(d_A=0\). The following are equivalent.
\begin{enumerate}
\item Along some sequence \(t\downarrow0\), the output on \(\ket+^{\otimes n}\) is fully separable.
\item There are \(a_{e,S}\ge0\) for \(\varnothing\ne S\subseteq e\) with
\begin{equation}
 \sum_{e\supseteq S}a_{e,S}\le d_S\quad(S\ne\varnothing),\qquad |h_e|\le g_e(a_e)\quad(e\in\E).
 \label{eq:budget}
\end{equation}
\item There are real numbers \(x_{e,i}\) for \(i\in e\) such that, for each nonempty \(S\subseteq N\),
\begin{equation}
\sum_{e\supseteq S}|h_e|\exp\left(2\sum_{i\in S}x_{e,i}-\sum_{i\in e}x_{e,i}\right)\le d_S .
\label{eq:exp}
\end{equation}
\item Every \(T_t\) belongs to the closure of finite LOCC protocols among the individual parties.
\end{enumerate}
These are also equivalent to all time maps admitting product Kraus decompositions, and to all time maps preserving full separability of physical inputs.
\end{theorem}

A mask missing from the union may have smaller support than the union. Higher-order noise elsewhere is unrestricted. Conversely, if some \(d_S=0\) \emph{inside} an active edge, no allocation can pay for that edge. In particular, nested active edges under the theorem's hypothesis give infeasibility, not a classification of arbitrary nested interactions. Testing \eqref{eq:exp} uses \(\sum_e |e|\) variables and \(\sum_e(2^{|e|}-1)\) exponential terms before grouping. This size is measured in the explicit list of subsets.

\subsection{Necessity: the cost of carrying coherence}
Use the local \(X\)-eigenbasis throughout this argument. Denote the vacuum \(\ket+^{\otimes n}\) by \(\ket\varnothing\); \(\ket S\) has a minus on precisely the sites in \(S\). Thus \(Z_A\ket S=\ket{S\triangle A}\). On the time-evolved vacuum write \(p_S=\bra S\rho\ket S\) and \(c_e=\bra e\rho\ket\varnothing\). Direct differentiation gives
\begin{equation}
 p_S(t)=td_S+O(t^2)\ (S\ne\varnothing),\qquad c_e(t)=-ith_e+O(t^2).
\label{eq:tangent}
\end{equation}
All remainders concern the fixed finite generator. In particular the probability \(Q_i=\sum_{S\ni i}p_S\) of an excitation at \(i\) is \(O(t)\).

For a normalized product \(\psi=\bigotimes_i(\alpha_i\ket{+}+\beta_i\ket{-})\), let
\[
 m_U(\psi)=\prod_{i\in U}|\alpha_i\beta_i|\prod_{i\notin U}|\alpha_i|^2
 =|\langle U|\psi\rangle\langle\psi|\varnothing\rangle|.
\]
For any \(q\in\B_U\), counting the powers of \(|\alpha_i|\) and \(|\beta_i|\) gives \(m_U=\prod_{S\subseteq U,\,S\ne\varnothing}p_S(\psi)^{q_S}\). This includes local zero amplitudes by continuity. On any sector \(D\) of a positive separable mixture \(d\mu\), H\"older's inequality now gives
\begin{equation}
 \int_D m_U\,d\mu\le g_U\left(\left(\int_D p_S(\psi)d\mu\right)_{S\subseteq U,S\ne\varnothing}\right)\le g_U(p).
\label{eq:holder}
\end{equation}
It bounds absolute amplitudes before cancellation. The three-qubit fourth-root bound is already in G\"uhne--Seevinck \cite[Observation 4]{gs}; balanced products of diagonal entries \cite[Sect.~5]{hk} and the Cauchy--Schwarz/H\"older method \cite{whg} are likewise established. The issue here is simultaneous allocation, not a new general separability test.

If a nonempty \(A\subseteq U\) has zero rate then \(g_U(p(t))=o(t)\). For \(A\ne U\) give \(A\) and \(U\setminus A\) weight \(1/2\) each. For \(A=U\) give each singleton mass \(1/[2(|U|-1)]\) and \(U\) mass \((|U|-2)/[2(|U|-1)]\). These are balanced and charge \(A\) strictly positively. Equation~\eqref{eq:tangent} proves the claim because each other factor has order at most \(t\).

Fix \(0<\delta<1\). In a product component call \(i\) active if \(|\beta_i|^2>\delta\), and call an edge active if all its sites are. When some \(i\in e\) is inactive choose distinct \(a,b\in e\setminus\{i\}\). Then \(m_e\le\sqrt\delta\,|\beta_a\beta_b|\). Its integral over that sector is at most \(\sqrt{\delta Q_aQ_b}\), by Cauchy--Schwarz. Summing over \(i\in e\), the cost of dropping components not activating \(e\) is \(O(t\sqrt\delta)\), with a constant independent of \(\delta\). This is where the minimum support size of three enters.

Now consider a component activating both \(e\) and \(f\), and set \(U=e\cup f\). Since \(|\beta_i|>\sqrt\delta\) on \(f\setminus e\),
\[
 m_e=m_U\prod_{i\in f\setminus e}\frac{|\alpha_i|}{|\beta_i|}
 \le\delta^{-|f\setminus e|/2}m_U.
\]
Equation~\eqref{eq:holder} and the zero rate in \(U\) make this sector's contribution \(o(t)\) at fixed \(\delta\). This estimate applies to a vanishing \emph{first-order} population even if no population is zero for \(t>0\). Singh's triangle-free argument uses exact zeros in a static state to constrain a separable decomposition \cite[Theorem III.2]{singh}; the small collision here uses a zero rate, not a forbidden finite-time outcome.

For each \(e\) retain the disjoint sector \(D_e\) activating \(e\) and no other edge. Project sites outside \(e\) onto their vacuum vectors, without renormalizing. The resulting positive operator \(\sigma_e\) on \(e\) is subnormalized and belongs to the separable cone; inequality~\eqref{eq:holder} is homogeneous, so it also applies to this operator. Its \(S\)-population, for each \(S\subseteq e\), is the original mixture's mass on the exact pattern \(S\) restricted to \(D_e\). Therefore
\[
 \sum_{e\supseteq S}p_S(\sigma_e)\le p_S(t),\qquad
 |c_e(t)-c_e(\sigma_e)|\le C_e t\sqrt{\delta}+o_\delta(t).
\]
The little-oh accounts for finitely many edge collisions. Along the separable sequence the decomposition at each time is arbitrary; no continuity of the decomposition was assumed. At fixed \(\delta\) choose a common subsequence on which all \(t^{-1}p_S(\sigma_e)\), \(S\ne\varnothing\), converge to \(a_{e,S}^{(\delta)}\). Boundedness is given by \eqref{eq:tangent}. Applying \eqref{eq:holder} to \(\sigma_e\) and dividing by \(t\) shows \(g_e(a_e^{(\delta)})\ge |h_e|-C_e\sqrt{\delta}\) with the same budget upper bounds. Letting \(\delta\downarrow0\) and taking another finite-dimensional subsequence proves \eqref{eq:budget}. Taking the limits in this order avoids assuming a threshold uniform over all rates.

\subsection{Sufficiency: an individual-party instrument}
For each \(e\) put \(v_S=2\mathbf1_S-\mathbf1_e\) in \(\mathbb R^e\). If \eqref{eq:budget} holds, all \(a_{e,S}>0\), since every subset receives positive mass in some balanced measure constructed above. The finite inequalities
\[
 v_S\cdot x_e\le\log(a_{e,S}/|h_e|)\quad(\varnothing\ne S\subseteq e)
\]
are feasible precisely when every nonnegative \(q\) with \(\sum_S q_Sv_S=0\) has \(\sum_S q_S\log(a_{e,S}/|h_e|)\ge0\), by Farkas' lemma. Nonzero such \(q\) normalize to \(\B_e\). This proves the equivalence of \eqref{eq:budget} and \eqref{eq:exp}, since for the reverse direction one can take the individual summands in \eqref{eq:exp} as allocations.

Here is a finite instrument for a single \(e\) of size \(k\), also usable when \(k=2\). Write \(r_i=\exp x_{e,i}\), \(r_S=\prod_{i\in S}r_i\), \(A=\prod_{i\in e}(1+r_i^2)\), and first suppose \(h_e>0\). Share a uniformly random odd-weight bit pattern \(\tau\) on \(e\), and choose a pivot \(j\) with \(\tau_j=1\). Each nonpivot site with \(\tau_i=0\) makes the two-outcome measurement with Kraus operators
\[
 \frac{I+s_i r_i Z_i}{\sqrt{2(1+r_i^2)}},\quad s_i=\pm1.
\]
Each nonpivot with \(\tau_i=1\) samples a fair sign \(s_i\) and applies \((I+i s_ir_iZ_i)/\sqrt{1+r_i^2}\). All nonpivot signs are sent to the pivot. The pivot applies the same type of unitary with \(s_j=(-1)^{(|\tau|+1)/2}\prod_{i\ne j}s_i\). Each measurement and each random choice is normalized. No trajectory is postselected.

In the Kraus expansion the products \(\prod_{i\in e}(I+i^{\tau_i}s_ir_i Z_i)\) enter with common factor \(1/(2^{k-1}\sqrt A)\). Averaging the sign characters eliminates a pair of subsets unless they coincide or are complementary. Indeed a character indexed by their symmetric difference has zero average over a sign-parity class unless this difference is empty or all of \(e\). Write \(w_i=i^{\tau_i}s_i\); the pivot rule makes \(\prod_i w_i=-i\). For a complementary pair \(S,e\setminus S\) the coefficient after stripping its radii is \(-i(-1)^{|\tau\cap(e\setminus S)|}\), viewing the bit string as its support. For a nonempty proper \(S\) this averages to zero: flip one bit inside and one outside \(S\). The only remaining off-diagonal terms are \(e,\varnothing\) and \(\varnothing,e\). Reversing the pivot sign if \(h_e<0\) gives the channel
\[
 \Phi_e(\rho)=\frac1A\left(\sum_{S\subseteq e}r_S^2Z_S\rho Z_S
          -i\,\sgn(h_e)r_e[Z_e,\rho]\right).
\]
Choose a Poisson clock of rate \(\lambda A\), where \(\lambda=|h_e|/r_e\). Its generator is \(\lambda A(\Phi_e-\id)\), with Hamiltonian \(h_e Z_e\) and flip rates \(\lambda r_S^2\) for \(\varnothing\ne S\subseteq e\). These are exactly the costs in \eqref{eq:exp}. Use independent clocks on different edges and fill the residual rates with shared-random product unitaries \(Z_S\). Truncation at a deterministic event count approximates the finite-time channel in norm because the total Poisson tail goes to zero. Thus \eqref{eq:exp} implies LOCC closure, without merely asserting that separated Kraus operators suffice for LOCC. The set of channels admitting product Kraus operators is closed: group each local input leg of the Choi matrix with its local output leg. The corresponding Choi matrices are precisely the separable positive operators with the channel trace constraint, a closed set in finite dimensions. Those channels preserve full separability, including under tensoring identities on local references. This closes the implication cycle and proves Theorem~\ref{th:budget}.

\section{Two triples and their repair threshold}\label{sec:star}
Take edges \(e_3=123,e_4=124\), with coefficients \(h_3,h_4\). Their shared subsets are \(1,2,12\). Give the nine masks of rate one inside at least one triple in Figure~\ref{fig:masks} a common rate \(\gamma>0\), and each triple a rate \(\eta>0\). The four additional rates on \(34,134,234,1234\) are arbitrary and nonnegative. Put \(R=(h_3^2+h_4^2)^{1/2}\).
\begin{proposition}\label{prop:cuts}
All time maps are cutwise LOCC in closure for every bipartition if and only if \(R\le\gamma\), regardless of the additional rates.
\end{proposition}
\begin{proof}
For necessity take \(12\,|\,34\). After partial transposition on one side in the real \(X\) basis, the principal block on excitations \(12,3,4\), divided by \(t\), tends for \(t\downarrow0\) to an arrow matrix with diagonal \(\gamma\) and off-diagonal couplings \(\pm i h_j\) from \(12\) to \(j\). This follows by transposing \(\ket{12j}\bra\varnothing\) in \eqref{eq:tangent}, with no term from the remaining masks. The smallest eigenvalue is \(\gamma-R\). A cutwise LOCC output from the vacuum must be PPT, giving necessity.

For sufficiency we record an explicit two-laboratory limit. Let \(A,B\) be Pauli involutions belonging to opposite labs. A term \(hAB\) with concomitant flip rates \(u,v>0\) on \(A,B\), respectively, has a cutwise implementation in closure whenever \(h^2=uv\). In the two-site instrument just proved, replace \(Z_1,Z_2\) by \(A,B\); this remains a local protocol because each factor is a Hermitian involution. Take the clock parameter \(\lambda\to\infty\), \(r_1^2=u/\lambda,\ r_2^2=v/\lambda\). The Hamiltonian coefficient is \(\sgn(h)\lambda r_1r_2=h\), local rates are exactly \(u,v\), and the unwanted \(AB\) flip rate \(uv/\lambda\) vanishes. Norm convergence of generators gives convergence of each time map. A zero coupling needs no controller.

If the core \(1,2\) is in one laboratory, each crossing triple is \(Z_{12}Z_j\); give its \(Z_j\) flip rate \(\gamma\) and allocate \(h_j^2/\gamma\) of the shared \(Z_{12}\) rate. If the core splits, a leaf with site 2 uses \(Z_1,Z_{2j}\); a leaf with site 1 uses \(Z_2,Z_{1j}\). Each type has at most \(\sum_j h_j^2/\gamma\) of the shared singleton rate, and each leaf-pair mask is charged only once. All allocations fit since \(R\le\gamma\). Parts wholly inside one laboratory are local unitaries. Append residual random phase flips, each a product across the cut. Finite compositions and norm limits stay in LOCC closure, by either independent clocks or the product formula. Sufficiency does not come from a positive partial-transpose test.
\end{proof}

\begin{corollary}\label{cor:repair}
If \emph{any one} of \(d_{34},d_{134},d_{234},d_{1234}\) vanishes, all time maps are fully LOCC in closure if and only if
\begin{equation}
 R\le \min\{\gamma,(\gamma^3\eta)^{1/4}\}.
 \label{eq:repair}
\end{equation}
When this fails, the all-plus state loses full separability at every sufficiently small positive time, even with arbitrarily large finite rates on the other three masks.
\end{corollary}
\begin{proof}
For three sites the four extremal balanced inequalities say \(h^2\le a_Sa_{e\setminus S}\) for each singleton \(S\), and \(h^4\le a_1a_2a_j a_{12j}\). To verify exhaustiveness, for \(q\in\B_e\) write \(u_i=q_{\{i\}}\), \(v_i=q_{e\setminus\{i\}}\) and \(w=q_e\). Inclusion probability \(1/2\) gives \(u_i-v_i=1/2-\sum_kv_k-w\), independent of \(i\). Counting total mass and using the three marginal equations gives \(u_i-v_i=w\) and \(2\sum_i v_i+4w=1\). Thus \(q\) is the mixture with weights \(2v_i\) on the complementary pairs and \(4w\) on the three singletons together with the triple.

Only \(1,2,12\) are shared. The paired constraint for \(12,j\) costs at least \(h_j^2/\gamma\) on \(12\). Write \(u_j,v_j\) for the singleton allocations on \(1,2\). With the leaf, the two core--leaf pairs and the triple granted their full rates, the other constraints become
\[
 u_j,v_j\ge h_j^2/\gamma,\quad
 \sqrt{u_jv_j}\ge h_j^2/\sqrt{\gamma\eta},
 \qquad \sum_j u_j,\sum_j v_j\le\gamma.
\]
Summing the first requirement yields \(R\le\gamma\). Cauchy--Schwarz gives \(R^2/\sqrt{\gamma\eta}\le\sum_j\sqrt{u_jv_j}\le\gamma\). Conversely for \(R>0\), grant \(u_j=v_j=\gamma h_j^2/R^2\) and allocate \(h_j^2/\gamma\) on the shared \(12\) mask. These choices satisfy all constraints under \eqref{eq:repair}; \(R=0\) is trivial. The missing-mask assumption now gives the converse from Theorem~\ref{th:budget}.
\end{proof}

In the opening example \(\gamma=1,\ h_j=3/5\), whence \(R^2=18/25\). With one missing bridge rate, the exact equal-triple rate needed for a full-party implementation is \(\eta=324/625\), larger than the assigned \(1/4\). Increasing \(d_{1234}\) alone can never repair a missing \(d_{34}\) at this triple rate. When all four bridge rates are positive, condition \eqref{eq:repair} still suffices but its necessity is not established by this argument. Figure~\ref{fig:threshold} therefore depicts the missing-mask family, not a phase diagram for the positive-rate example.
\begin{figure}[H]
\centering\includegraphics[width=\platewidth]{figures/missing-mask-threshold.pdf}
\caption{Exact boundaries when at least one of \(d_{34},d_{134},d_{234},d_{1234}\) vanishes. Writing \(x=R/\gamma\) and \(y=\eta/\gamma\), each cut works for \(x\le1\); one implementation among individual parties exists exactly when also \(y\ge x^4\). The arrow changes only the triple rate. The curve and the portion of the dashed boundary above it are included in the individual-party region. Here and throughout, implementation refers to norm closure.}\label{fig:threshold}
\end{figure}

\section{A witness that remains useful with positive rates}\label{sec:witness}
An unavailable noise pattern gave a sharp allocation converse. To handle the fully populated example we use instead two coherences of the \emph{same} physical state.
\begin{lemma}\label{lem:two}
For any fully separable four-qubit state, in any fixed local product basis, let \(p_S=\rho_{S,S}\) and \(c_j=\rho_{12j,\varnothing}\) in occupation notation. Then
\begin{equation}
 (|c_3|+|c_4|)^2
 \le \sqrt{p_1p_2}\left(\sqrt{p_3p_{123}}+\sqrt{p_4p_{124}}
                         +2\sqrt{p_{12}p_{34}}\right).
 \label{eq:finite}
\end{equation}
\end{lemma}
\begin{proof}
In a pure product component with nonzero vacuum amplitudes let
\(a=|\alpha_1\beta_1\alpha_2\beta_2|\,|\alpha_3\alpha_4|^2\)
and \(r_j=|\beta_j/\alpha_j|\). The component contributes magnitude \(ar_j\) to coherence \(j\). The identities \(a=\sqrt{p_1p_2},\ ar_j^2=\sqrt{p_jp_{12j}},\ ar_3r_4=\sqrt{p_{12}p_{34}}\) hold before mixing. For a mixture the triangle inequality followed by Cauchy--Schwarz bounds the left side by \((\int a)(\int a(r_3+r_4)^2)\). Apply Cauchy--Schwarz to each population pair inside each integral to obtain \eqref{eq:finite}. Approximate products with a zero vacuum amplitude by products with none. Both sides of the final inequality are continuous and any fully separable state in finite dimensions is a finite mixture. No optimality of the witness is required.
\end{proof}
The same argument works for any number of leaves sharing the pair \(1,2\). For arbitrary nonnegative weights \(b_j\), let \(A=\sqrt{p_1p_2}\), \(B_j=\sqrt{p_jp_{12j}}\), and \(G_{jk}=g_{\{1,2,j,k\}}(p)\) on exact global populations. Then
\[
 \left(\sum_j b_j|c_j|\right)^2\le
 A\left(\sum_j b_j^2 B_j+2\sum_{j<k}b_jb_k G_{jk}\right).
\]
Indeed extend \(a\) by the vacuum factors on all leaves, replace \(r_3+r_4\) in the proof by \(\sum_j b_jr_j\), and bound the crossed moments \(\int ar_jr_k=\int m_{\{1,2,j,k\}}\) by~\eqref{eq:holder}. This is a statement for nonnegative weights, not a positive-matrix claim for signed weights. Choosing the balanced pair \(12,jk\) gives \(G_{jk}\le\sqrt{p_{12}p_{jk}}\), as used in Lemma~\ref{lem:two}.

In particular, if the all-plus output for the rates in Figure~\ref{fig:masks} is fully separable along some sequence \(t\downarrow0\), divide \eqref{eq:finite} by \(t^2\) and use \eqref{eq:tangent}. Keeping \(d_{34}=\varepsilon\) free gives
\[
 36/25\le1+2\sqrt{\varepsilon},\qquad
 \varepsilon\ge121/2500.
\]
The remaining three bridge rates do not enter, provided they are finite. At \(\varepsilon=1/100\) the normalized left-minus-right gap tends to \(6/25>0\). Thus the output is not fully separable for every sufficiently small positive time, despite every cut being classical by Proposition~\ref{prop:cuts}. Conversely, when either coupling is deleted and all fifteen rates stay fixed, take \(r_i=2/3\) on the remaining triple in the instrument of Section~\ref{sec:alloc}. Its costs on each singleton, pair and the triple are respectively \(9/10,\ 2/5,\ 8/45\), within the available \(1,1,1/4\); unused rates are random flips. Thus neither interaction by itself causes this failure. The number \(121/2500\) is only necessary for allowing separable outputs to accumulate at zero time: meeting it does not provide a repair protocol.

\subsection{Rational certificate at a specified time}
The generator is a sum of commuting unitary and noise superoperators. Because each noise event translates the \(X\)-basis labels by an independent Poisson flip, the net flip distribution is given by finite Fourier inversion on \((\mathbb Z/2)^4\):
\begin{equation}
 P_A(t)=\frac1{16}\sum_{z\subseteq N}(-1)^{|A\cap z|}
 \exp\left(-2t\sum_{S:|S\cap z|\text{ odd}}d_S\right).
 \label{eq:fourier}
\end{equation}
Indeed one Poisson clock of rate \(d\) contributes parity expectation \(\exp(-2td)\) to each character that changes sign under its flip, and one to each unchanged character. Put \(c=\cos(3t/5),s=\sin(3t/5)\). Before the random translation the state vector is
\[
 c^2\ket\varnothing-ics(\ket{123}+\ket{124})-s^2\ket{34}.
\]
The \(34\) ket follows from \(123\triangle124=34\). Thus the population vector is the convolution of \(P\) with weights \(c^4,c^2s^2,c^2s^2,s^4\) on these four labels. Its first coherence is
\[
 c_3=-ics\,[c^2(P_\varnothing-P_{123})+s^2(P_{124}-P_{34})],
\]
and \(c_4\) is obtained by exchanging leaves.

At the positive rates in Figure~\ref{fig:masks}, \(t=1/1000\), these formulas give the following rational enclosures for the two sides \(L,R'\) of \eqref{eq:finite}:
\begin{align*}
 1.40371454774495&<L/t^2<1.40371454774497,\\
 1.24342367147826&<R'/t^2<1.24342367147828 .
\end{align*}
One rational-arithmetic evaluation of the Fourier formula uses the degree-32 Taylor sum for \(e^{-x}\) as the upper endpoint and the degree-33 sum as the lower endpoint. The analogous alternating sums indexed by \(k=0,\ldots,16\) and through \(17\) enclose \(\sin x,\cos x\). Every argument is in \([0,1]\). Propagate all expressions by interval addition and multiplication with rational endpoints. For an endpoint \(y\ge0\), use the two successive multiples of \(10^{-60}\) bracketing the square root via integer square root of \(\lfloor10^{120}y\rfloor\). The supplementary scripts \texttt{controls/fourier.py} and \texttt{controls/verify.py} evaluate the Fourier formula and an independent parity convolution, respectively. Their internal grids differ, but they give identical outward-rounded endpoints at the reported precision. Starting at \(P_\varnothing=1\), the second script convolves each independent noise clock in turn with the two masses \(1-q,q\), where \(q=(1-\exp(-2td_S))/2\) is the odd-event probability. It translates the four displayed amplitudes directly, with outward rounding on a \(10^{-70}\) grid. Both routes use alternating-series bounds; the second script uses terms indexed through \(32,33\) for all three scalar functions. These enclosures prove \(L>R'\) without a floating-point decision, completing Theorem~\ref{th:example}. Both evaluations concern the same exact state and inequality; the tabulated endpoints are rigorous bounds, not exact values of the transcendental expressions.

Figure~\ref{fig:controls} compares all seven certified evaluations. For the all-positive example at \(t=10^{-3}\),
\[
 0.1602908762666853386998247\;\le\; (L-R')/t^2
 \;\le\;0.1602908762666853386998248 .
\]
The chosen times certify examples, not lifetimes. At \(d_{34}=1/20\) and \(t=10^{-6}\), with the other three bridge rates one, the same inequality does not detect entanglement. Failure to violate it is not a separability certificate.
\begin{figure}[H]
\centering\includegraphics[width=\platewidth]{figures/finite-time-controls.pdf}
\caption{Seven evaluations of the two-coherence witness with \(h_3=h_4=3/5\), \(\gamma=1\) and \(\eta=1/4\). Unlisted bridge rates are zero in the upper four rows; in the lower three, \(d_{134}=d_{234}=d_{1234}=1\). A filled circle marks a strictly positive lower bound, ruling out full separability at the indicated time. The open diamond marks a negative upper bound: the test is inconclusive. Coordinates and labels are rounded from rational enclosures, not fitted.}\label{fig:controls}
\end{figure}

\section{Scope of the separation}
The allocation result uses two distinct facts. A common missing noise rate makes a product component carrying two edge coherences negligible to first order. A finite local sign-and-phase instrument pays exactly the rate vector described by a feasible allocation. Neither argument assumes a preferred decomposition of a mixed state, and no identification of general separable channels with LOCC is involved. In a fully positive rate table the first argument no longer applies. The explicit example there rests on a sufficient witness of incompatibility, not on a characterization of the whole cone.

The result concerns a compatible Pauli axis at each qubit and product phase flips. It does not address general noncommuting Hamiltonians, arbitrary Lindblad operators or a universal relation between two-laboratory and many-laboratory classical feedback. For the example it is the impossibility of maintaining \emph{one} fully separable description of a physical product input, in the presence of all the shared noise, that rules out a classical protocol for the individual parties.

\Needspace{9\baselineskip}\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs and a rational-arithmetic numerical certificate. No human proof verification or formalization is claimed.

\end{document}